\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1.05in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Equivalence of Weighted One-Counter Automata},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfsubject={Formal languages and computational complexity},
  pdfkeywords={one-counter automata, equivalence, algebraic series, ambiguity, PSPACE}
}

\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\DeclareMathOperator{\Span}{span}
\DeclareMathOperator{\adj}{adj}
\DeclareMathOperator{\lcm}{lcm}
\newcommand{\eps}{\varepsilon}
\newcommand{\PSPACE}{\textnormal{\textsc{pspace}}}
\title{Equivalence of Weighted One-Counter Automata}
\author{Qian Peng\thanks{Corresponding author: \texttt{qianpeng@student.unimelb.edu.au}}
  \and Peiwei Wu}
\date{December 31, 2026}

\begin{document}
\maketitle

\begin{abstract}
Series equivalence of weighted one-counter automata with binary rational
weights is in \PSPACE. Equivalence is decidable over every effective
field. Paths on the same prefix may reach different heights, and silent
moves are allowed provided each word has finitely many successful paths
before cancellation. Over any field, inequivalent machines with \(p\)
states in total differ on a word of length at most \(2^{O(p^6)}\) in
real time or \(2^{O(p^8)}\) with silent moves.

The first distinguishing word in length-lexicographic order consists of
literals and powers of short words, with polynomial total length when
each period is counted once. Laurent polynomial matrices record
displacements away from zero, yielding block relations with errors in
a common space of suffix functions. At a suitable block length, a
triangular minor bounds how often blocks reducible to earlier ones
can occur. Independent variables for the gaps between marked letters
isolate the word even in positive characteristic, and an order
estimate for quadratic systems bounds its length.

The deterministic space bound extends to language equivalence for
unambiguous one-counter automata and their explicit grammar presentations.
Allowing two accepting paths per word makes language equivalence
undecidable even in real time, by reduction from inclusion for
deterministic real-time one-counter automata.
\end{abstract}

\section{Introduction}\label{sec:intro}

In a one-state automaton let \(a\) push and \(b\) pop, with all weights
one and every height accepting. From any positive height the two moves
can be made in either order and leave the counter where it started.
At zero the push must come first. If \(S(x)\) is the value of \(x\)
and \(r(x)\) the weight at zero after \(x\), then for every prefix \(x\)
and suffix \(y\),
\[
 S(xaby)-S(xbay)=r(x)\,S(y).
\]
A run ending above zero after \(x\) contributes equally to both terms.
At zero only \(ab\) is possible, and it leaves the counter at zero
for \(y\). Since \(r(\eps)=S(\eps)=1\), the matrix of differences
indexed by \(x\) and \(y\) has rank one.

In general, a prefix can distribute weight over many heights. Knowing
which heights are reachable does not tell us whether their contributions
will cancel on a given suffix. Mathew, Penelle, Saivasan and
Sreejith~\cite{MPSS23} gave a polynomial-time equivalence algorithm
for real-time machines under \emph{counter-determinacy}, which requires
all paths on each prefix to agree on the height. They left equivalence
without this restriction open.

We prove decidability over every effective field by looking for
linear relations among short blocks. In the example, every prefix
gives a multiple of the same suffix function. In general, the errors
due to the zero test lie in one small space of suffix functions
common to \emph{all} the relations we use.

\subsection{The model and the first distinguishing word}

Each instance has a finite ordered alphabet \(A\) and a field \(F\).
A configuration consists of a state and a height in \(\mathbb N=\{0,1,\ldots\}\).
Each edge specifies a source, a target, a test for zero or positive
height, a label and a displacement in \(\{-1,0,1\}\). Decrements require
positive height. In real time every label belongs to \(A\), whereas
a silent edge has label \(\eps\) and consumes no input. Initial weights
select states at height zero, and final weights depend on the state
and the test at the last configuration. All weights, including edge
weights, lie in \(F\). We omit choices of weight zero and retain parallel
edges as distinct choices.

A successful path is a finite sequence of legal edges between an initial
and a final choice. Its word is the concatenation of its labels and its
weight is the product of the initial, edge and final weights. The value of
a word is the sum of the weights of all its successful paths. We require
\emph{finite success}, meaning finitely many such paths per word before
any cancellation. This holds automatically in real time. With silent
moves there may still be infinitely many unsuccessful paths on one
input. Finite success and any stated ambiguity bound are promises.
The upper bounds hold for every finite alphabet. The general
undecidability result already holds over a fixed binary alphabet.

Two machines are equivalent if their values agree on every word. We
form their disjoint sum, negating the initial weights of the second,
and write \(f\colon A^*\to F\) for the difference series. Let \(p\ge 1\)
be the combined number of states. We order words by length and then
lexicographically, writing \(\prec\) for this order. The \emph{first witness}
is the least \(w\) with \(f(w)\ne 0\), when one exists.

We bound the length of the first witness and show that it has a
short description by literals and powers. With exponents in binary,
this description fits in polynomial space. We use the parameters
\begin{equation}\label{eq:parameters}
\begin{gathered}
 b=1\ \text{in real time},\qquad b=p\ \text{when silent steps are allowed},\\
 L=4bp^2+2,\qquad H=p(2bL+1),\qquad J=(H+1)L,\\
 q=11(p+1)^2,\qquad h=qL^2,\qquad K=4J,\qquad
 N=h\,2^{h-2}(K+1)^2 .
\end{gathered}
\end{equation}

\begin{theorem}\label{thm:main}
Over any field, if \(f\ne 0\), its first witness has length at most \(N\)
and admits a representation
\begin{equation}\label{eq:description}
\begin{gathered}
 w=v_0u_1^{e_1}v_1\cdots u_s^{e_s}v_s,\qquad
 e_i\ge 1,\qquad 1\le |u_i|\le L,\\
 \sum_{i=1}^s |u_i|\le J,\qquad \sum_{i=0}^s |v_i|\le 3J .
\end{gathered}
\end{equation}
The \(v_i\) may be empty and \(s\) may be zero. Series equivalence is
decidable over every effective field. For rational weights encoded in
binary it is in deterministic polynomial space.
\end{theorem}

An effective field admits algorithms for the field operations and
equality. In real time \(L=O(p^2)\) gives \(N=2^{O(p^6)}\), and with
silent steps \(L=O(p^3)\) gives \(N=2^{O(p^8)}\). Only the state count
and the choice of model enter the witness bound. The rational case
includes exact comparison of acceptance probabilities when each value
is the sum of the probabilities of finitely many successful paths.

\begin{corollary}\label{cor:ambiguity}
For two one-counter automata with at most one accepting path per word on
each side, language equivalence is in \PSPACE, with the same witness
bound. This also holds for unambiguous one-counter grammars as defined in
Section~\ref{sec:grammar}. For every fixed \(c\ge 2\), equivalence of
languages of machines with at most \(c\) accepting paths per word is
undecidable, already in real time. The same lower bound holds for the
corresponding grammars.
\end{corollary}

With unit weights over \(\mathbb Q\), an unambiguous acceptor computes
the indicator of its language. The upper bound follows from
Theorem~\ref{thm:main} and the path--tree correspondence in
Section~\ref{sec:grammar}. At higher finite ambiguity the theorem
still decides equality of path counts. Asking whether the counts
vanish on the same words is already undecidable by the inclusion
result of Böhm and Göller~\cite[Proposition~1]{BG}.
Section~\ref{sec:ambiguity} also gives a self-contained reduction.

\subsection{Proof architecture}

Why study the first witness \(w\)? Replacing a block of \(w\)
by an earlier word gives a word of value zero. We find a length at
which all but a few blocks act like linear combinations of earlier
blocks up to a suffix error. At each occurrence of a reducible block,
the error alone must account for the value of the witness. These
errors are linearly independent even for overlapping occurrences,
so the dimension of their common space bounds the number of such
positions. Between them the word traces a walk in a graph where each
strongly connected component containing a cycle is itself a cycle.

Full turns around the cycles give the powers. To bound their exponents,
we mark every literal letter and the first letter of each power.
We record the gap lengths in separate variables and check each period
with a cycle. The prescribed lengths then single out \(f(w)\) as a
coefficient. By minimality all coefficients of smaller total degree
vanish. An order estimate then bounds \(|w|\), with an exponential
factor depending only on the system for one gap.

In the table, \(U\) is the space of suffix errors and \(d_L(f;U)\) is
the dimension spanned by blocks of length at most \(L\) modulo those
errors.

\begin{center}
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}lll@{}}
\hline
\textbf{Source} & \textbf{Construction} & \textbf{Bound}\\
\hline
Lemma~\ref{lem:quotient} & Laurent polynomial matrices &
 \(\dim U\le H,\ d_L(f;U)\le pH\)\\
Lemma~\ref{lem:context} & Factor graph of the witness &
 \(\sum |u_i|\le J,\ \sum |v_i|\le 3J\)\\
Section~\ref{sec:grammar} & First-return grammar &
 \(q=11(p+1)^2\) coordinates\\
Section~\ref{sec:detection} & Marked letters and cycles &
 \(k\le K\) marks, \(d=L\) states per gap\\
Theorem~\ref{thm:gaps} & Order in the gap variables &
 \(|w|\le N\) for \(h=qL^2\)\\
\hline
\end{tabular}
\end{center}

The inequality \(pH<L(L+1)/2\) links the first two rows. We prove the
dimension criterion in Section~\ref{sec:contexts}. To verify it in
Section~\ref{sec:counter}, we count silent moves with a formal variable
and specialize only on complete words. The length argument in
Section~\ref{sec:gaps} uses the quadratic system of Section~\ref{sec:grammar}.
For the space bound, Section~\ref{sec:space} evaluates each described
word on the original automaton. Section~\ref{sec:related} derives a
further bound for rational weights via commutative algebraic series
and explains where the dimension argument can fail for a general stack.

\section{A dimension criterion for word contexts}\label{sec:contexts}

In the opening example, exchanging the two letters adds a multiple
of one fixed suffix function to each row of the context matrix.
Modulo the span of that function, the two blocks are indistinguishable.
For a general series, the description \eqref{eq:description} follows
when the number of independent blocks modulo a fixed finite-dimensional
space of suffix functions falls below a certain quadratic threshold.

Let \(f\colon A^*\to F\) be arbitrary. For a middle word \(v\), the
matrix \(M_v\) has rows indexed by prefixes and columns by suffixes,
with entries
\[
 M_v(x,y)=f(xvy).
\]
For a subspace \(U\subseteq F^{A^*}\) of suffix functions, let
\([M_v]_U\) be the family \(\big(M_v(x,\cdot)+U\big)_{x\in A^*}\).
In a linear relation among these families, the same coefficients must
work for every prefix. This means that each row of the corresponding
linear combination of matrices lies in \(U\). We write
\[
 d_L(f;U)=\dim_F\Span\{[M_v]_U: |v|\le L\}.
\]

\begin{lemma}\label{lem:context}
Let \(L\ge 1\) and \(H\ge 0\) be integers. Suppose \(\dim_F U\le H\) and
\begin{equation}\label{eq:threshold}
 d_L(f;U)<L(L+1)/2 .
\end{equation}
If \(f\ne 0\), its first witness satisfies \eqref{eq:description} with
\(J=(H+1)L\).
\end{lemma}

\begin{proof}
The order \(\prec\) is preserved by attaching a common prefix and
suffix. Thus substituting an earlier block into the first witness
gives a word of value zero. We scan the blocks in increasing order
through length \(L\), retaining \(v\) precisely when \([M_v]_U\)
enlarges the span. At some length \(1\le\ell\le L\) we retain at
most \(\ell\) words, since otherwise the positive lengths alone
would violate \eqref{eq:threshold}. We call the retained words of
this length \emph{allowed}. For every disallowed \(v\) of length
\(\ell\), the dependence gives an error matrix
\begin{equation}\label{eq:relation}
 E_v=M_v-\sum_{a\prec v}c_{v,a}M_a,\qquad E_v(x,\cdot)\in U
 \quad\text{for every }x .
\end{equation}
The sum may include words shorter than \(v\).

Let \(w\) be the first witness. In order of increasing starting
position, write \(w=x_i t_i y_i\) for each occurrence of a disallowed
factor \(t_i\) of length \(\ell\). Evaluating the errors on all these
suffixes gives the square matrix
\[
 \big(E_{t_i}(x_i,y_j)\big)_{i,j}.
\]
On the diagonal we recover \(f(w)\), since every earlier block in
\eqref{eq:relation} gives zero in the original context. Above the
diagonal, \(j>i\) implies \(|y_j|<|y_i|\), so every contributing word
is shorter than \(w\). The matrix is lower triangular with nonzero
diagonal, so its rank counts the occurrences, including overlaps. Since
all rows are restrictions of functions in the \emph{same} space \(U\),
there are at most \(H\) occurrences in total. Separate rank bounds for
the \(E_v\) would give only a bound per disallowed word.

We cut out the leftmost disallowed block, keep it as a literal and
repeat on the suffix to its right. Each of the at most \(H+1\) pieces
left between or outside the cuts has only allowed length-\(\ell\)
factors. A piece shorter than \(\ell\) is itself a literal. To read
any other piece, we draw one directed edge per allowed word, from
its prefix of length \(\ell-1\) to its suffix of the same length,
labelled by its last letter. The successive factors trace a walk whose
initial vertex followed by the edge labels spells the piece. This
also works for \(\ell=1\), when the sole vertex is the empty word.

The edge bound rules out branching within any strongly connected
component containing a cycle. Indeed, strong connectivity gives a
closed walk visiting every internal edge. Repeating the walk forever
and prepending its initial vertex gives an infinite word whose
length-\(\ell\) factors are precisely the words on those edges. Let \(P(i)\)
count its distinct length-\(i\) factors. Every factor extends to the
right, so \(P(i+1)\ge P(i)\). Since \(P(0)=1\) and \(P(\ell)\le\ell\),
equality holds for some \(i<\ell\). Every length-\(i\) factor then has
a unique right extension. The last \(i\) letters of a vertex determine
the label of its next internal edge, even for \(i=0\). Distinct edges
from a vertex have distinct labels, so each vertex has exactly one
outgoing internal edge. By strong connectivity the component is a
single directed cycle.

A walk cannot reenter a component it has left. In a cyclic component
it makes some number of full laps from its entry vertex, followed by
a proper initial segment of a lap. The full laps, when present, spell
one power. Since the cycles are disjoint, the period lengths in one
piece sum to at most the number of edges, hence at most \(\ell\).
Edges in partial laps and edges between components are pairwise
distinct, contributing at most \(\ell\) literal letters in addition
to the \(\ell-1\) letters of the initial vertex. Over all pieces the
period lengths sum to at most \((H+1)\ell\le J\). Including the removed
blocks gives at most \(2(H+1)\ell+H\ell\le 3J\) literal letters.
Joining adjacent literals yields \eqref{eq:description}.
\end{proof}

\section{The one-counter quotient}\label{sec:counter}

To apply Lemma~\ref{lem:context} to the difference series \(f\) of
Section~\ref{sec:intro}, we first ignore the zero test. The positive-height
transitions act by translation, so a Laurent exponent records their
net displacement. Restoring the test introduces the errors for which
we need a common space of suffix functions.

\begin{lemma}\label{lem:quotient}
For the parameters of \eqref{eq:parameters} there is a subspace
\(U\subseteq F^{A^*}\) such that
\begin{equation}\label{eq:dimension}
 \dim_F U\le p(2bL+1),\qquad d_L(f;U)\le p^2(2bL+1).
\end{equation}
\end{lemma}

The choice \(L=4bp^2+2\) makes the second bound strictly smaller than
the threshold in \eqref{eq:threshold}, since
\(L(L+1)/2-p^2(2bL+1)=3L/2-p^2>0\). In real time each error stays near
zero throughout a short block. Silent moves can take it arbitrarily far.
Section~\ref{sec:specialization} recovers the dimension bound using a
common determinant power.

\subsection{Height as a Laurent exponent}\label{sec:realtime}

In real time the distribution after a prefix is a row polynomial
\(P(z)=\sum_{j\ge 0}P_j z^j\) with one coordinate per state. The
coefficient of \(z^j\) sums path weights at height \(j\), including
initial weights.
For label \(a\), let \(A_a(z)\) be the matrix whose entry at \((i,j)\)
sums \(\omega z^e\) over edges from \(i\) to \(j\) of weight \(\omega\)
and displacement \(e\) enabled at a positive height. We define \(Z_a(z)\)
similarly for the zero test and put \(B_a=Z_a-A_a\). The exact update is
\begin{equation}\label{eq:onestep}
 P\longmapsto P A_a+P_0 B_a .
\end{equation}
The correction \(P_0B_a\) replaces the contribution from height zero
and thus cancels any term at \(z^{-1}\).

For \(v=a_1\cdots a_m\), let \(A_v=A_{a_1}\cdots A_{a_m}\), with
empty product \(I\). The distribution after the block is
\(P A_v+R_v(P)\), where the exponents in \(R_v(P)\) lie in \([-m,m]\).
The error is initially zero, and each application of \eqref{eq:onestep}
multiplies the old error by \(A_a\) and adds the current height-zero
row times \(B_a\). Thus the support radius grows by at most one per
letter.

For \(m\le L\) the matrices \(A_v\) span a space of dimension at most
\(p^2(2L+1)\). In any linear relation among them, the terms \(P A_v\)
cancel for every prefix distribution \(P\). The corresponding combination
of actual distributions is therefore supported in \([-L,L]\), and in
fact in \([0,L]\) since actual heights are nonnegative. Let \(U\) be
the span of the suffix functions from the \(p(L+1)\) configurations
at these heights. Continuing the combined distribution gives a function
in \(U\). Hence \(A_v\mapsto[M_v]_U\) extends linearly to the span of
the \(A_v\), proving \eqref{eq:dimension} for \(b=1\).

\subsection{Silent steps and specialization}\label{sec:specialization}

A silent stretch can be arbitrarily long even if it contributes to
no successful path. We attach a factor \(t\) to each silent edge,
with \(t\) commuting with \(z\). For a complete word \(w\), finite
success gives a polynomial \(f_t(w)\in F[t]\) with \(f_1(w)=f(w)\).
A prefix distribution may have infinitely many coefficients in \(t\).
Fixing the silent length fixes the total number of steps, so each
coefficient has finite height support and the intermediate rows lie
in \(F[z][[t]]^{1\times p}\).

For instance, a silent push into a nonaccepting state with only a
silent stay loop of weight one contributes a geometric series to the
prefix distribution. The loop gives a factor \(1-t\) in the determinant
below. We therefore postpone specialization at \(t=1\) until we have
relations on complete words.

Each finite path splits uniquely into a leading silent stretch followed
by a sequence of input letters, each with its own trailing silent
stretch. Any stretch may be empty. Let \(P\) be the distribution just
before the next letter \(a\), and \(Q\) the distribution after \(a\)
and its stretch. A path counted by \(Q\) ends either with \(a\) or with
a silent move, giving
\[
 Q=P A_a+P_0 B_a+t(Q A_\eps+Q_0 B_\eps).
\]
Here \(P_0,Q_0\) denote coefficients of \(z^0\), still series in \(t\),
and the matrices for the silent label are defined as in
Section~\ref{sec:realtime}. To collect the terms involving \(Q\), set
\[
 D=\det(I-tA_\eps),\qquad C=\adj(I-tA_\eps),\qquad G_a=A_a C .
\]
Multiplication on the right by \(C\) gives
\begin{equation}\label{eq:adjugate}
 DQ=P G_a+(P_0B_a+tQ_0 B_\eps)C .
\end{equation}
The determinant has \(z\)-exponents in \([-p,p]\) and \(D|_{t=0}=1\).
Each cofactor uses at most \(p-1\) entries with exponents in \([-1,1]\).
Since \(P_0\) and \(Q_0\) carry no powers of \(z\), both \(G_a\) and
the correction in \eqref{eq:adjugate} have exponents in \([-p,p]\)
even if \(Q\) has unbounded height support.

We use a common multiplier to compare blocks of different lengths.
Let \(Q_v\) be the distribution after the block starting from \(P\),
with \(Q_\eps=P\) for the empty block. For \(v=a_1\cdots a_m\),
\(m\le L\), we obtain
\begin{equation}\label{eq:padded}
 D^L Q_v=P S_v+R_v(P),\qquad S_v=D^{L-m}G_{a_1}\cdots G_{a_m}.
\end{equation}
Both \(S_v\) and \(R_v(P)\) have \(z\)-exponents in \([-pL,pL]\).
Indeed, with multiplier \(D^m\) after \(m\) letters the error has
radius at most \(pm\), starting at zero. For the next letter,
\eqref{eq:adjugate} multiplies the old error by \(G_a\) and adds
\(D^m\) times the new correction. Both terms have radius at most
\(p(m+1)\). The extra factor \(D^{L-m}\) lets us combine different
lengths in \eqref{eq:relation}.

At \(t=1\) we must retain enough independent relations, while the rows
left by all of them together must still span a space of dimension at
most \(H\). We use minors of two different matrices.

For the first requirement, we flatten each \(S_v\) into a column indexed
by state pair and height exponent. This gives a matrix over \(F[t]\)
of rank \(r\le p^2(2pL+1)\) over \(F(t)\).
Among its nonzero \(r\)-minors we choose one of least order of vanishing
at \(t=1\). Its columns form a basis, and restriction to the selected
rows is injective on their span. Cramer's rule on these rows expresses
each nonpivot column in the basis. Every nonzero numerator is another
\(r\)-minor up to sign, so its order of vanishing is at least that of
the denominator. All coefficients are therefore regular at one.

We normalize the relation vectors \(c_j(t)\) to have the identity
matrix on nonpivot coordinates. For \(r=0\) they are the coordinate
vectors. The identity submatrix keeps the \(c_j(1)\) linearly independent
even if \(D(1,z)=0\). For each prefix \(x\) we form the row of complete
word values
\begin{equation}\label{eq:suffix}
 W_{x,j}(t;y)=\sum_{|v|\le L} c_{j,v}(t) f_t(xvy),\qquad y\in A^* .
\end{equation}

For the second requirement we bound the joint rank over all prefixes
and relations before specialization. Laurent expansion at zero embeds
\(F(t)\) into \(F((t))\), since a rational function has at most a finite
pole there. We work with rows over \(F[z,z^{-1}]((t))\), a vector space
over \(F((t))\). For each \(x\) let \(P\) be its distribution, including
the leading silent stretch even for \(x=\eps\). By
\eqref{eq:padded}, multiplying \(\sum_v c_{j,v}(t)Q_v\) by \(D^L\)
cancels the terms \(P S_v\). Every resulting row lies in the span of
the state unit rows times \(z^i\) for \(-pL\le i\le pL\). Multiplication
by \(D^L\) is injective because its constant term in \(t\) is one.
Thus the original combinations span a space of dimension at most
\(H=p(2pL+1)\).

These combinations involve only nonnegative heights. Continuation
along each suffix is \(F((t))\)-linear on their span.
At a fixed \(t\)-degree only finitely many terms enter each silent
stretch and only finitely many heights contribute to the final weights.
Since the preceding stretch is already included, continuation starts
with the first suffix letter or, for the empty suffix, the final test.
Taking all suffixes at once gives the rows in \eqref{eq:suffix}, of
joint rank at most \(H\) over \(F((t))\).

We can now specialize without evaluating any prefix distribution at
one. Every entry of \eqref{eq:suffix} is rational and regular there.
All minors of size \(H+1\) vanish as Laurent series, hence as rational
functions, and still vanish at one. Even for infinitely many suffixes
this bounds the dimension of the span \(U\) of the rows
\(W_{x,j}(1;\cdot)\) by \(H\). Indeed, the evaluation columns of any
\(s\) independent functions span \(F^s\), since a nonzero linear
functional annihilating all columns would give a dependence. Choosing
\(s\) basis columns would then exhibit a nonzero minor.

By the definition of \(U\), the vectors \(c_j(1)\) give relations on
the families \([M_v]_U\). There is one independent relation per nonpivot
word, so \(d_L(f;U)\le r\). This proves Lemma~\ref{lem:quotient}.
\hfill\(\square\)

\section{From a periodic description to a length bound}\label{sec:gaps}

Lemmas~\ref{lem:context} and~\ref{lem:quotient} bound the total length
of the literals and periods in \eqref{eq:description} but leave the
exponents free. We mark letters and give each gap its own variable,
including the two end gaps. For suitable marks and matrices, the first
nonzero total degree counts exactly the unmarked letters of the witness.
It remains to bound this degree for a quadratic system.

Throughout this section the system size \(q\) and the matrix size \(d\)
are positive integers.

A \emph{proper quadratic word system} with \(q\) coordinates is an
equation and output of the form
\begin{equation}\label{eq:proper}
 Y=\sum_{a\in A} b_a a+B(Y,Y),\qquad g=\lambda Y .
\end{equation}
Here \(b_a\in F^q\), \(\lambda\) is a scalar row of length \(q\), and
\(B\) is bilinear. On series the \(i\)-th component of \(B(U,V)\) is
\(\sum_{j,r}\beta_{ijr} U_j V_r\), where multiplication concatenates
words in the indicated order. We take the solution with zero constant
term. It exists and is unique by induction on word length, since all
contributing splits in the quadratic term have two nonempty parts.
Section~\ref{sec:grammar} constructs such a system for the nonempty
coefficients of \(f\).

\subsection{A formal order estimate}\label{sec:order}

Each gap gives a system in one variable. We first bound the order for
one system, then show that for any number of independent gaps the
exponential factor depends only on the number of coordinates \emph{per gap}.
For a nonzero series in commuting variables let \(\nu\) denote the least
total degree of a monomial with nonzero coefficient. We call a
zero-constant solution in one variable a branch.

\begin{lemma}\label{lem:order}
Let \(y=bz+B'(y,y)\) be a branch with \(h\ge 1\) coordinates over \(F\),
where \(B'\) is bilinear and \(z\) is scalar. For a polynomial \(P\)
in the coordinates of degree at most \(m\ge 1\), if \(P(y)\ne 0\) then
\begin{equation}\label{eq:order}
 \nu P(y)\le 2^{h-1}m .
\end{equation}
For finitely many such branches in independent variables, each with \(h\)
coordinates, a polynomial of total degree at most \(M\) on all their
coordinates has order at most \(2^{h-1}M\) after evaluation, provided
the result is nonzero.
\end{lemma}

\begin{proof}
We bound \(s=\nu P(y)\) by comparing it with the dimension of a
polynomial quotient. The case \(s=0\) is immediate. For \(s>0\) we
have \(b\ne 0\), since for \(b=0\) the unique branch is zero. A linear
change of coordinates takes \(b\) to the first unit vector and transforms
\(P,B'\) accordingly. With \(X=(X_1,\ldots,X_h)\), set
\[
 g_1(X)=P(X),\qquad
 g_i(X)=X_i-B'_i(X,X)\quad(2\le i\le h),\qquad
 (d_1,\ldots,d_h)=(m,2,\ldots,2).
\]
The first branch equation recovers \(z=X_1-B'_1(X,X)\). With \(X_1=u\)
the remaining equations \(g_i=0\), \(2\le i\le h\), determine
\(X_2,\ldots,X_h\) uniquely as series in \(u\) with zero constant
terms, degree by degree. Substituting \(u=y_1(z)=z+O(z^2)\) recovers
the original branch by uniqueness and preserves order. Thus \(g_1\)
has order \(s\) on this parametrization.

The order \(s\) measures the intersection at the origin, but other
components of the equations \(g_i=0\) could make the full polynomial
quotient infinite-dimensional. We therefore deform the equations
toward pure powers. For an indeterminate \(\eta\), let
\[
 G_i=(1-\eta)g_i+\eta X_i^{d_i},\qquad
 \mathcal A=F(\eta)[X_1,\ldots,X_h]/(G_1,\ldots,G_h).
\]
To bound the dimension from above, let \(a=1+\sum_i(d_i-1)\). In the
space of polynomials of degree at most \(a\) we consider the columns
\[
 X^\alpha\quad(0\le \alpha_i<d_i\text{ for all }i),\qquad
 X^\gamma G_i\quad(|\gamma|\le a-d_i).
\]
At \(\eta=1\) every monomial of degree at most \(a\) occurs, since
one outside the first list is divisible by some \(X_i^{d_i}\).
Some maximal minor is therefore nonzero at \(\eta=1\), so the columns
span over \(F(\eta)\). In the quotient every monomial of degree at
most \(a\) reduces to the first list, whose degrees are below
\(a\). For a monomial of higher degree, reducing a factor of degree
\(a\) strictly lowers the degree of each resulting term. Induction gives
\(\dim_{F(\eta)}\mathcal A\le\prod_i d_i=2^{h-1}m\).

To bound the dimension from below, we show that \(1,X_1,\ldots,X_1^{s-1}\)
are independent in \(\mathcal A\). With \(X_1=u\), the equations \(G_i=0\)
for \(2\le i\le h\) have a unique zero-constant solution in \(F[[\eta,u]]\).
The linear part in the unknowns at the origin is the identity, so at each
total degree all other terms use previously determined coefficients.
We denote the value of \(G_1\) on this solution by \(T(\eta,u)\).
Setting \(\eta=0\) recovers the parametrization above and gives
\(\nu_u T(0,u)=s\).

A dependence in \(\mathcal A\) would express a nonzero linear
combination of the indicated powers as \(\sum_i H_iG_i\) in the
polynomial ring over \(F(\eta)\). Clearing the denominators of that
combination and of \emph{all} the \(H_i\) before substituting gives
\[
 \sum_{j=0}^{s-1} a_j(\eta)u^j=T(\eta,u)R(\eta,u),
 \qquad a_j\in F[\eta],\quad R\in F[[\eta,u]],
\]
with some \(a_j\ne 0\). If every \(a_j\) is divisible by \(\eta\),
then so is \(R\), since \(F[[u]]\) is a domain and \(T(0,u)\ne 0\).
After cancelling the largest common power of \(\eta\), reduction modulo
\(\eta\) gives a nonzero polynomial of degree less than \(s\) divisible
in \(F[[u]]\) by a series of order \(s\). This contradiction proves
\(s\le\dim_{F(\eta)}\mathcal A\) and hence \eqref{eq:order}.
The example \(y_1=z,\ y_{i+1}=y_i^2,\ P=y_h^m\) attains equality over
every field.

For several branches the issue is cancellation between products. On
each branch we choose a basis that records both degree and order.
Let \(V_j\) be the space of evaluated polynomials of degree at most
\(j\). Starting with \(1\) in \(V_0\), we extend the basis successively
through \(V_M\), keeping its orders distinct. When a new evaluated
monomial has the same order as a basis element, we cancel its leading
term with a multiple of that element. This procedure terminates because
each cancellation strictly raises the order unless the remainder
vanishes, and only finitely many orders are occupied. We adjoin each
nonzero remainder as soon as its order is new.
An element first added at level \(j\) has order at most \(2^{h-1}j\)
by the first assertion, with order zero at level zero.

Factoring each monomial by branch shows that basis products with levels
summing to at most \(M\) span all the required evaluations. Since the
variables are independent, each product has a unique monomial of least
total degree whose exponent vector records the order in each variable.
Distinct products therefore have distinct leading monomials, so in
any nonzero linear combination those of smallest degree survive.
Their degree is at most \(2^{h-1}M\), as required.
\end{proof}

\subsection{Independent gaps and the interval expansion}\label{sec:intervals}

The block index counts the marks already read. A diagonal block reads
within a gap, and a step to the next block reads a mark. For \(k\ge 0\)
marks the \(k+1\) gaps have independent commuting variables
\(z_0,\ldots,z_k\). For each \(a\in A\) let the test matrices be
arbitrary \(d\)-square matrices \(A_{i,a}\) for \(0\le i\le k\) and
\(C_{i,a}\) for \(0\le i<k\), all over \(F\). We substitute for \(a\)
the upper block bidiagonal matrix \(\Phi(a)\) with blocks
\[
 \Phi(a)_{ii}=z_i A_{i,a},\qquad \Phi(a)_{i,i+1}=C_{i,a},
\]
and all other blocks zero. We multiply in word order, with the identity
for the empty word. The \emph{profile} is block \((0,k)\) of
\(\sum_w g(w)\Phi(w)\).

For \(u=a_1\cdots a_m\), put \(A_{i,u}=A_{i,a_1}\cdots A_{i,a_m}\).
At multidegree \((m_0,\ldots,m_k)\), the coefficient in the profile is
\[
 \sum_{\substack{|u_i|=m_i,\ 0\le i\le k\\ a_1,\ldots,a_k\in A}}
 g(u_0a_1u_1\cdots a_ku_k)\,
 A_{0,u_0} C_{0,a_1} A_{1,u_1}\cdots C_{k-1,a_k} A_{k,u_k},
\]
with just the first gap when \(k=0\). Indeed, the lengths determine
exactly when the block index advances. We call \(k+\sum_i m_i\) the
\emph{word length} of this coefficient. Every block substitution is
well defined coefficientwise, since at most \(k\) steps can occur
without increasing total degree. The split of a word into two factors
corresponds to matrix multiplication through the block reached at the
split, so substitution respects the products in \eqref{eq:proper}.

Even a single repeated letter shows why the gaps need distinct
variables. Let \(d=1\) and \(k=2\). For the letter \(a\) set
\(C_{0,a}=C_{1,a}=A_{1,a}=A_{2,a}=1\) and set all other test entries
to zero. The initial gap must be empty. In \(aaa\) the unmarked
letter can follow either mark, so the part of total degree one is
\[
 g(aaa)z_1+g(aaa)z_2 .
\]
Either coefficient recovers \(g(aaa)\). Identifying \(z_1\) and \(z_2\)
would erase this information in characteristic two.

\begin{theorem}[Independent-gap cutoff]\label{thm:gaps}
Let \(h=qd^2\) and \(C_d=2^{h-1}\max\{1,h/2\}\).
For any nonzero scalar linear combination over \(F\) of the profile
entries, some coefficient is nonzero at a word length at most
\begin{equation}\label{eq:gap}
 \begin{cases}
 2^{h-1}, & k=0,\\[2pt]
 k+2^{h-1}\!\left(h\binom{k+1}{2}-(2k-1)\right), & k\ge 1
 \end{cases}
 \quad\le C_d(k+1)^2 .
\end{equation}
In particular, vanishing of \(g\) through this cutoff forces every
profile for these \(d,k\) to vanish in all degrees.
\end{theorem}

\begin{proof}
The diagonal blocks give independent branches. Once we know them,
we can solve a linear system for each off-diagonal block in terms of
blocks on shorter intervals. Related endpoint systems and recursive
splits occur for letter-bounded languages of \(\mathrm{GF}(2)\)-grammars
in Makarov~\cite{MakBound} and Makarov and Movsin~\cite[preprint, Section~2]{MM}.
Here the blocks are matrices over an arbitrary field. We follow one
term through the interval splits, since each interval it uses saves
one degree in the bound when we clear denominators.

Let \(Y_{ij}\) be the column of \(q\) evaluated blocks in position
\((i,j)\), and \(y_i=Y_{ii}\). Extend \(B\) using ordinary matrix
multiplication in each ordered product. Each diagonal satisfies
\[
 y_i=z_i\sum_a b_a A_{i,a}+B(y_i,y_i).
\]
Flattening the \(q\) matrices into \(h\) scalar entries gives a branch of
Lemma~\ref{lem:order} in the variable \(z_i\). For \(k=0\) the scalar
output is linear in these entries, giving the first case of
\eqref{eq:gap}.

For \(i<j\), separating the two end terms in block multiplication gives
\[
 \begin{aligned}
 T_{ij}Y_{ij}&=E_{ij}+\sum_{i<r<j} B(Y_{ir},Y_{rj}),\\
 T_{ij}&=I-B(y_i,\cdot)-B(\cdot,y_j),
 \end{aligned}
 \qquad
 E_{ij}=
 \begin{cases}
  \sum_a b_a C_{i,a},&j=i+1,\\
  0,&j>i+1 .
 \end{cases}
\]
In flattened coordinates \(T_{ij}\) is an \(h\)-square matrix with
affine-linear entries in the branch coordinates and identity constant
matrix. Thus \(\Delta_{ij}=\det T_{ij}\) has degree at most \(h\) and
constant term one. Every entry of \(\adj T_{ij}\) has degree at most
\(h-1\). Multiplying by \(\adj T_{ij}/\Delta_{ij}\) determines
\(Y_{ij}\) from shorter intervals.

For \(k\ge 1\), recursively expanding a scalar entry of \(Y_{0k}\)
gives a full binary tree of intervals for each term. Each split of
\([i,j]\) gives \([i,r]\) and \([r,j]\). The leaves are the \(k\)
unit intervals with constant right sides, so there are \(k-1\)
internal nodes. No interval occurs twice in one term. A descendant is
strictly shorter than its ancestor, and intervals in different subtrees
of a split have disjoint interiors. A common denominator for all entries
and their scalar combinations is therefore
\[
 \mathcal D=\prod_{0\le i<j\le k}\Delta_{ij}.
\]
Even when two determinants agree, the product includes a factor for
each position.

There are \(m_k=\binom{k+1}{2}\) intervals in all. After we clear the
denominator, a term contains an adjugate entry for each of its
\(2k-1\) tree intervals and a determinant for each missing interval.
All coefficients of the splits, marks and output are scalars in \(F\).
Thus the numerator has total degree at most
\[
 (2k-1)(h-1)+(m_k-2k+1)h=h m_k-(2k-1)
\]
in the diagonal coordinates. The evaluated denominator is a unit with
constant term one, so a nonzero output has the order of its evaluated
numerator. The independent-branches bound of Lemma~\ref{lem:order},
with the \(k\) marked letters added to convert degree to word length,
gives the second case of \eqref{eq:gap}. A nonzero constant numerator
has order zero. The last inequality follows from
\(k\le 2^{h-1}(2k-1)\) and \(m_k\le (k+1)^2/2\) for \(k\ge 1\), and
from the definition of \(C_d\) for \(k=0\). Since each coefficient
uses only words of its stated length, the vanishing assertion follows.
\end{proof}

\subsection{Isolating the first witness}\label{sec:detection}

Theorem~\ref{thm:gaps} applies to any choice of test matrices. We
choose them so that one coefficient receives a single contribution,
from the witness itself.

If \(f(\eps)\ne 0\), the empty word itself gives the bound. Suppose
\(f(\eps)=0\) and that \(g\) in \eqref{eq:proper} agrees with \(f\) on
nonempty words. Let \(w\) be the first witness and fix a description
\eqref{eq:description} supplied by Lemmas~\ref{lem:context}
and~\ref{lem:quotient}. We mark every literal letter and the first
letter of each power \(u_i^{e_i}\). The number of marks satisfies
\[
 k=\sum_i |v_i|+s\le 3J+\sum_i|u_i|\le K .
\]
Each gap has \(d=L\) states numbered from zero, with a prescribed entry
and exit. The gap after the first letter of a power \(u^e\), where
\(u=a_1\cdots a_m\), uses the directed cycle
\[
 j\xrightarrow{\ a_{j+1}\ }(j+1)\bmod m
 \qquad(0\le j<m).
\]
The state records the number of period letters already read modulo
\(m\). Since the mark has read \(a_1\), the entry is \(1\bmod m\)
and the exit is zero. The gap length in \(w\) is \(em-1\). The matrices
\(A_{i,a}\) are the zero--one adjacency matrices of these edges, with
unused states isolated. In every other gap all letter matrices are zero
and both endpoints are state zero, forcing that gap to be empty.

For the mark between gaps \(i\) and \(i+1\), \(C_{i,a}\) is the matrix
unit from the prescribed exit to the next entry on the required
letter, and zero otherwise. The first letter of the next power thus
separates two adjacent powers even when no literal intervenes. A
one-letter period of exponent one simply leaves an empty gap.

In the profile entry from the first gap's entry state to the last
gap's exit state, the prescribed lengths force a unique path through
each cycle. Each mark forces its letter. Thus the coefficient is
\(g(w)=f(w)\) in every characteristic. All coefficients of smaller
word length vanish by minimality of \(w\), so Theorem~\ref{thm:gaps}
with \(h=qL^2\ge 2\) gives
\[
 |w|\le h\,2^{h-2}(k+1)^2\le N .
\]

The same argument gives a zeroness criterion for any series \(f=g\)
presented by \eqref{eq:proper} over an effective field. It suffices to
supply \(L,H\) and promise \eqref{eq:threshold} for some \(U\) of
dimension at most \(H\). With \(J=(H+1)L\), \(K=4J\), and
\(h=\max\{2,qL^2\}\), one can test through the bound \(N\) in
\eqref{eq:parameters} without knowing \(U\) or the detecting matrices.
For example, if \(d_L(f;U),\dim U\le c(L+1)\) at every scale for an
integer \(c\ge 1\), possibly with different spaces, then \(L=2c+1\)
gives \(c(L+1)<L(L+1)/2\).

\medskip
\noindent\emph{Remark on the period bound.}
A longer search for a length with few allowed words can yield shorter
periods. Let \(s_0=2bp^2\) and \(T=s_0^2+p^2\). The proof of
Lemma~\ref{lem:quotient}
works at scale \(T\), with error dimension at most \(H_T=p(2bT+1)\)
and block dimension at most \(s_0T+p^2\). If every length from \(s_0\)
through \(T\) retained at least \(s_0+1\) words, these layers alone would
contribute
\[
 (T-s_0+1)(s_0+1)=s_0T+p^2+1 .
\]
Thus at some length \(\ell\ge s_0\) the graph in the proof of
Lemma~\ref{lem:context} has at most \(s_0\) edges. Its cycles have
length at most \(s_0\), while the literal and period budgets still
hold with \(J_T=(H_T+1)T\). The same marking argument therefore gives
the additional bound
\[
 |w|\le h_0\,2^{h_0-2}(4J_T+1)^2,\qquad h_0=q s_0^2 .
\]
The smaller exponent comes at the cost of a possibly larger number of
marks. This description and the one in Theorem~\ref{thm:main} need
not coincide.

For a pair with state counts \(p_1,p_2\) we can also apply the
quotient construction to each machine separately. Modulo the sum of
the two error spaces each family for the difference is the difference
of the projected families. Hence the dimension bounds add. In the
calculation above we may replace \(p^2\) in the block count and in
\(T\) by \(p_1^2+p_2^2\), and take \(s_0=2\sum_i b_i p_i^2\), where
\(b_i=1\) in real time and \(b_i=p_i\) otherwise. The same upper bound
\(H_T\) still suffices for the sum of the error spaces.

\section{From paths to a quadratic grammar}\label{sec:grammar}

To apply Section~\ref{sec:detection} we still need a proper quadratic
system for the nonempty coefficients of \(f\). First returns give a
binary grammar, but silent cycles may give some variables infinitely
many empty derivations. We therefore match paths with finite trees
before summing weights. Finite success will then let us obtain a proper
system with at most \(q=11(p+1)^2\) coordinates.

\subsection{The drain state and first returns}\label{sec:drain}

A successful path may end above zero. To give it a unique continuation
back to zero, we add a state \(\partial\). At each original state and
height test with nonzero final weight, a silent stay edge to \(\partial\)
carries that weight. From \(\partial\) the only move is a silent
decrement of weight one while positive, and acceptance is at
\((\partial,0)\) with weight one. Each successful path gains one final
edge and as many decrements as its ending height. Since no input can
be read after entry into \(\partial\), deleting this segment recovers
a successful path of the same weight.

With \(r=p+1\), the \(r\)-square matrices \(S_i,U_i\) describe stay and
up edges at sign \(i\), where \(0\) means zero and \(1\) means positive.
The matrix \(D_-\) describes down edges at positive height. Each edge
contributes a production of its label, possibly \(\eps\), with its
weight. Parallel productions remain distinct.

A variable \((G_0)_{st}\) describes paths from \((s,0)\) to \((t,0)\).
A variable \((G_1)_{st}\) describes paths from \((s,j)\) to \((t,j)\)
for any \(j>0\) that never go below \(j\). Translation of heights shows
that this description is independent of \(j>0\). For \(i=0,1\), the
grammar productions are given by the matrix equations
\begin{equation}\label{eq:grammar}
 G_i=I+S_i G_i+B_i C_i,\qquad B_i=U_i G_1,\qquad C_i=D_-G_i .
\end{equation}
The identity contributes an empty production of weight one at each
diagonal entry. For a product \(XY\), the \((s,t)\) entry gives a binary
production with children \(X_{su},Y_{ut}\) for each intermediate state
\(u\), of weight one. There are five step matrices and six other matrices,
hence \(11r^2\) variables. The output is the linear combination of
\((G_0)_{s\partial}\) with the initial weights. A tree's weight is the
product of its production weights and its initial choice.

For any given path, exactly one alternative in \eqref{eq:grammar}
applies. An empty path gives \(I\), and an initial stay leaves
a path of the same type. Otherwise the path begins with an up step,
whose matching down step is the first return to the starting height.
The intervening segment has type \(G_1\) and the remainder type \(G_i\).
The intermediate states fix every product index, including the state
just before the down step. Induction on the number of steps now gives
a unique tree. Conversely, the height condition in \(G_1\) forces the
down step selected by a tree to be the first return, so reading the
step leaves recovers the path. This correspondence distinguishes even
successive silent moves by their positions.

\subsection{Eliminating empty and unit productions}\label{sec:normalize}

The path--tree bijection gives finite success at the output. To extend
it to each useful variable we trim the grammar, keeping all choices
distinct so that cancellation cannot hide an infinite family of trees.

Starting from variables with terminal or empty rules, we repeatedly
mark a head when all children of one of its rules are marked. Induction
on tree height shows that the marked variables are precisely those
with a finite tree. After discarding unproductive rules, we keep
only what is reachable from a productive output choice. Each remaining
variable occurs in a successful tree, since the siblings along a
reachability path can be completed to finite trees. Removing one such
occurrence leaves a fixed context into which we can insert any tree
of the variable. Infinitely many trees of one yield would then give
infinitely many successful paths on one word. Thus each useful variable
has finitely many trees per word. If no output remains, the series is
zero.

The same marking procedure starting only with empty rules identifies
the nullable variables. Dependencies through rules deriving the empty
word are acyclic on useful variables. Indeed, a cycle could be completed
with empty siblings and a final empty tree, and iterating it would
produce infinitely many empty trees. Finite recursion therefore computes
the sum \(e_X\) of empty-tree weights for each variable \(X\). We keep
the output's empty coefficient separately.

For nonempty yields we keep terminal and binary rules and delete the
empty rules. Each binary rule \(X\to YZ\) of weight \(c\) also gives
\(X\to Z\) of weight \(c e_Y\) if \(Y\) is nullable, and \(X\to Y\)
of weight \(c e_Z\) if \(Z\) is nullable. A binary node of nonempty
yield either keeps two nonempty children or loses exactly one empty
child. Summing the independent choices for each omitted tree gives
precisely the indicated coefficients. Two empty children contribute
only to the empty sums.

After a second trimming for nonempty yields, the useful unit rules
also form an acyclic graph. Restoring a fixed empty tree at each
omitted child would turn a cycle into a repeatable context, again
contradicting finite success. For each starting variable we can thus
contract every path of zero or more unit rules followed by a terminal
or binary rule. We multiply weights along each path and sum over
the alternatives, preserving every nonempty coefficient.

The terminal weights give \(b_a\) in \eqref{eq:proper}, the binary
weights give the entries of \(B\), and the output choices give
\(\lambda\). Since we introduced no variables after \eqref{eq:grammar},
padding with zeros gives exactly \(q\) coordinates. The argument of
Section~\ref{sec:detection} now proves the witness bound in
Theorem~\ref{thm:main}. Over an effective field we decide equivalence
by testing the empty coefficient separately and computing all nonempty
coefficients through length \(N\) by the proper recursion.

\subsection{Grammar inputs}

By a one-counter grammar here we mean the indexed presentation
\eqref{eq:grammar} with explicit step productions, initial choices and
designated endpoints as above. The control indices and step rules recover
the counter transitions directly. The drain can equally be supplied as
part of the grammar with a designated zero endpoint. Counting paths and
counting parse trees agree, including for the empty word. For ordinary
unweighted grammars the individual choices can be retained when
contracting, so unambiguity is preserved. The state counts of the
recovered machines determine the bound. A general context-free grammar
with the promise that its language is one-counter need not supply these
data. For the witness bound alone, an upper bound on the state count of
a representation of the same \emph{series} suffices.

\section{Polynomial space for binary rational weights}\label{sec:space}

The finite search in Section~\ref{sec:normalize} faces two space
constraints. A candidate word can have exponential length, and the
integer used to test its value can have exponentially many bits.
We read the word from \eqref{eq:description} and use the original
weights, avoiding the coefficients produced by grammar elimination.
A bound on successful path length reduces evaluation to one entry of
a matrix power, which Section~\ref{sec:moduli} tests using small moduli.

The input lists the alphabet, states and edges explicitly. Each rational
weight has a binary numerator and a nonzero binary denominator. All logarithms
are to base two. The parameters \(L,H,J,q,h,K\) are polynomial in \(p\),
and \(\log N=O(h+\log(K+1))\). A description \eqref{eq:description}
of a word of length at most \(N\) stores at most \(4J\) letters and
\(J\) exponents, each of at most \(\log N+1\) bits. We enumerate all
such descriptions, including \(w=\eps\), checking lengths in binary.
To read the letter at a given position, we subtract the lengths of
preceding blocks and, inside a power, reduce the zero-based offset
modulo the period length. Block boundaries and letter indices also
take polynomial space. The search needs neither the error space nor
the marking matrices.

\subsection{A bound on successful path length}\label{sec:pathlength}

The trees of \eqref{eq:grammar} bound the silent moves on successful
paths. For a word \(w\) of length \(n\le N\) every such path has at most
\begin{equation}\label{eq:time}
 R=4q\,2^q(N+1)
\end{equation}
steps, including silent steps. To see why, label each variable node
before contraction by the half-open interval of input positions
yielded by its subtree. If the same variable occurred twice on an
ancestor chain with the same interval, all side yields in the
intervening context would be empty. Iterating that context inside
the successful tree would contradict finite success.

Every branch of an all-empty subtree therefore has at most \(q\)
variable nodes. Binary branching gives at most \(2^q\) leaves, settling
\(n=0\). For \(n>0\), deleting all empty subtrees and contracting unary
chains leaves a full binary tree with \(n\) terminal leaves and \(n-1\)
branching nodes. Each of these \(2n-1\) nodes together with its preceding
unary chain accounts for at most \(q\) variable nodes, since the interval
is constant on that chain. Each original nonempty node has at most one
empty child. Restoring the empty subtrees brings the leaf count to at most
\[
 n+q(2n-1)2^q .
\]
Each step of the extended path, including each drain move, has a step
leaf. The bounds for \(n=0\) and \(n>0\) both imply \eqref{eq:time}
for the extended and original paths. In particular a successful path
never exceeds height \(R\).

\subsection{An integer matrix entry}\label{sec:power}

By Section~\ref{sec:pathlength} it suffices to track heights through
\(R\). After making all denominators positive we take their product
\(D_0\) over the input weights. Its bit length is at most one plus the
sum of their bit lengths.

The implicit graph has a source, a sink and vertices \((i,s,j)\) for
\(0\le i\le n\), a control state \(s\), and \(0\le j\le R\). From the
source an edge chooses the initial state at position and height zero
with its initial weight. The original transitions retain their weights
and respect the test and height range. A silent step leaves the position
unchanged, while a reading step matches the next letter and advances
one position. At \(i=n\) we may still take silent steps or follow an
edge to the sink carrying the appropriate final weight. The only edge
out of the sink is a loop of weight one.

The sink loop lets us pad each successful path to a walk of length
\(R+2\). We multiply the weight of \emph{every} edge, including this
loop, by \(D_0\). Let \(T_w\) be the integer adjacency matrix obtained
by summing parallel entries. With \(\sigma,\tau\) the source and sink,
we have
\begin{equation}\label{eq:modular}
 A_w=(T_w^{\,R+2})_{\sigma,\tau}=D_0^{\,R+2} f(w).
\end{equation}
Indeed, each successful path of \(j\) steps gives one walk of length
\(R+2\), with one initial edge, one final edge and \(R-j\) sink loops.
Conversely, stopping at the first arrival at the sink recovers the
initial choice, path and final choice. The path bound prevents any loss
from the height or time restriction. Matrix multiplication sums over
all these choices, and scaling contributes the same factor to every walk.

\subsection{Small moduli suffice}\label{sec:moduli}

The integer \(A_w\) of Section~\ref{sec:power} may have exponentially
many bits. A bound on its magnitude tells us how many moduli suffice.
Let \(E\ge 1\) bound the number of choices out of any vertex, counting
parallel edges separately, and let \(B_0\ge 1\) bound
the absolute scaled weight of any one edge. The number of listed edges
and initial and final choices plus one suffices for \(E\). Let \(a\ge 1\)
satisfy \(EB_0<2^a\), for instance the binary length of \(EB_0\), and
put \(r_0=a(R+2)\). Counting walks gives
\[
 |A_w|\le (EB_0)^{R+2}<2^{r_0}.
\]
It suffices to test \eqref{eq:modular} modulo every integer from \(2\)
to \(2r_0\), because their least common multiple is at least \(2^{r_0}\).

To see this, let \(r\ge 1\) be an integer. For a prime \(\ell\),
counting multiples of each power of \(\ell\) in the factorials gives
the exponent of \(\ell\) in \(\binom{2r}{r}\) as
\[
 \sum_{j\ge 1}
 \left(\left\lfloor\frac{2r}{\ell^j}\right\rfloor
       -2\left\lfloor\frac{r}{\ell^j}\right\rfloor\right).
\]
Each summand is zero or one, and vanishes for \(\ell^j>2r\).
The sum is at most the exponent of \(\ell\) in \(\lcm(1,\ldots,2r)\).
Thus \(\binom{2r}{r}\) divides this least common multiple. Also
\(\binom{2r}{r}=\prod_{i=1}^r(r+i)/i\ge 2^r\). With \(r=r_0\), a zero
residue for every tested modulus forces \(A_w=0\) by the strict size
bound. A modulus sharing a factor with \(D_0\) may conceal a nonzero
entry, but the full set of tests still detects it without any modular
division.

Vertex indices, exponents up to \(R+2\) and moduli up to \(2r_0\) all
have polynomial bit length. For \(t>1\) and \(u=\lfloor t/2\rfloor\),
we evaluate an entry modulo the current modulus by the identity
\[
 (T_w^t)_{ij}=\sum_v (T_w^u)_{iv}\,(T_w^{t-u})_{vj}.
\]
For each middle vertex we compute the two factors in succession,
keeping only the indices, one returned factor and the running residue.
At \(t=1\) we scan the input for applicable edges. To scale an edge
weight we divide \(D_0\) exactly by its original denominator and multiply
by its numerator. Between two reductions modulo \(m\), a product of
residues plus a residue is less than \(m^2+m\), so the temporary
registers also have polynomial bit length. The recursion has depth
\(O(\log(R+2))\), and the outer loops over descriptions and moduli
reuse the space of the stack. Thus polynomial space suffices.
Each loop has at most singly exponentially many iterations, and each
recursive call branches over at most singly exponentially many vertices.
The total time is \(2^{\operatorname{poly}(\text{input size})}\).
This proves the deterministic polynomial-space claim and completes
Theorem~\ref{thm:main}.

\medskip
\noindent\emph{Remark on finite fields.}
For any fixed finite field the same search takes polynomial space.
The padded graph uses the original weights and a unit sink loop.
Each entry can be evaluated directly in the field, so no scaling or
loop over moduli is needed.

\section{The exact ambiguity threshold}\label{sec:ambiguity}

The inclusion result of Böhm and Göller~\cite[Proposition~1]{BG}
already gives undecidability at ambiguity two. For complete deterministic
real-time one-counter automata \(P,Q\), we complement \(P\) and take
its disjoint union with \(Q\). The resulting machine has
\(1-\mathbf 1_{L(P)}(w)+\mathbf 1_{L(Q)}(w)\) accepting paths on \(w\).
It is universal exactly when \(L(P)\subseteq L(Q)\). Thus testing
language equivalence with a universal acceptor would decide inclusion.
The direct reduction below shows which words escape both branches.

\subsection{Why two-counter halting is undecidable}\label{sec:twocounters}

We use deterministic programs with finite control, two nonnegative
counters initially zero and a halt location. Each instruction concerns
one counter. An increment has a specified successor. A conditional
branches on zero without changing the counter, or decrements a positive
counter and takes the positive branch. Dudenhefner~\cite[Definition~2
and Theorem~6]{Dudenhefner} records undecidability even with fall-through
conventions for increments and zero branches, allowing initial counter
values. A forced prefix of increments installs those values.

For completeness we give the simulation, starting from Turing machine
halting. A halting decider would yield a machine that, on a valid
machine code \(x\), queries the decider on \((x,x)\), loops on a positive
answer and halts otherwise. Running the machine on its own code
contradicts either answer.

We first allow finitely many counters. The finite control stores the
scanned symbol and machine state. Each side of the tape is a stack
with the nearest cell on top. A move pushes the written symbol on one
side and pops the other, reading a blank from an empty stack. For a tape
alphabet of size \(b-1\), the digits \(1,\ldots,b-1\) encode the symbols.
A stack is a base-\(b\) integer with its top as least significant digit
and the empty stack encoded by zero. A push of \(d\) maps \(x\) to
\(bx+d\). Transferring \(x\) to a zero scratch counter with \(b\)
increments per unit, transferring back and adding \(d\) implements
this map. A pop transfers one unit to the scratch counter per group of
\(b\), keeping the remainder in finite control. Transferring back the
quotient leaves the scratch counter zero. Initialization uses a fixed
sequence of pushes, and each operation terminates.

Two counters suffice for all these operations. The first holds
\(\prod_i \ell_i^{n_i}\) for the simulated values \(n_1,\ldots,n_m\)
and distinct primes \(\ell_i\). The second is zero between operations.
One increment initializes the product to one. An increment of \(n_i\)
multiplies the product by the fixed \(\ell_i\) using the same transfer
routine. For a conditional decrement, division by \(\ell_i\) places
the quotient in the second counter and the remainder in finite control.
A zero remainder means \(n_i>0\), so transferring back the quotient
performs the decrement. Otherwise the zero branch restores the product
by transferring back \(\ell_i\) units per quotient unit and adding the
remainder. All loops use conditional decrements and fixed sequences of
increments. A control-only jump can use an increment followed by a
guaranteed positive decrement of the same counter. The two-counter
program thus halts exactly when the simulated computation halts.

\subsection{Two complete real-time checkers}\label{sec:checkers}

A word describes a purported computation of a program from
Section~\ref{sec:twocounters}, ending at the first visit to halt.
Giving each control edge its own letter distinguishes the two branches
of a conditional. Both checkers can then follow the same control path
while each checks only its own counter.

For \(i=1,2\), the deterministic real-time one-counter checker \(P_i\)
starts at the program's initial location. Each letter must name an
edge leaving the current location. If the instruction concerns counter
\(i\), the checker verifies the branch against its own height and
performs the update. For the other counter it follows the indicated
edge without changing height. An increment needs no guard beyond the
source location. Any error, including a letter after halt, leads to a
rejecting sink with a stay loop on each letter. Acceptance requires
the halt location at the end, regardless of height. Specifying each
move for both signs makes the checker complete.

Every genuine halting history passes both checks. Conversely, if both
checkers accept, their common control location and their two heights
agree with the claimed computation by induction on prefixes. At each
step the checker responsible for the instruction has verified that the
step is legal.

Since each checker has exactly one run per word, exchanging accepting
and rejecting states complements its language. The disjoint union of
the complements, with both initial states available, has accepting
path count
\[
 2-\mathbf 1_{L(P_1)}(w)-\mathbf 1_{L(P_2)}(w).
\]
This count is at most two and vanishes precisely on genuine halting
histories. The union is equivalent to the one-state universal real-time
acceptor if and only if the program does not halt. A language equivalence
algorithm for any fixed bound \(c\ge 2\) would decide halting by reversing
its answer.

\medskip
\noindent\emph{Remark on the alphabet.}
The edge names can be encoded by distinct binary blocks of a common
positive length. Each checker stores a partial block in finite control
with the counter unchanged and performs the indicated move on the last
bit. Before complementation both checkers reject invalid blocks and
incomplete final blocks. The union therefore accepts every malformed
word and misses exactly the encoded halting histories, including the
empty word if the program starts at halt.

Over a unary alphabet a word is determined by its length, so
Parikh's theorem~\cite{Parikh} makes every unweighted one-counter
language effectively regular, regardless of ambiguity.

By Section~\ref{sec:drain} every accepting path corresponds
to exactly one parse tree and conversely. The same lower bound follows
for the grammar presentations and hence for context-free grammars at
each such ambiguity bound, proving Corollary~\ref{cor:ambiguity}.

\section{Relation to earlier work and limits of the method}\label{sec:related}

The checkers in Section~\ref{sec:checkers} separate equality of path
counts from equality of supports. For series equivalence we can let
paths disagree on the counter height because, at a fixed state, all
positive heights admit the same moves. This observation explains both
the extension beyond counter-determinacy and the difficulty with a
general stack.

\subsection{Determinism, weights and probabilities}

Valiant and Paterson~\cite{VP} proved decidability of language equivalence
for deterministic one-counter automata. Böhm, Göller and Jan\v{c}ar~\cite{BGJ}
proved NL-completeness and a polynomial bound on the length of a
distinguishing word. In the weighted setting, Mathew, Penelle, Saivasan
and Sreejith~\cite[Definitions~5 and~6]{MPSS23} distinguish general
real-time weighted one-counter automata from those satisfying
counter-determinacy. In the latter, all paths on a given input from
the initial configuration have the same counter effect. Their
Theorems~1 and~3 give a translation to weighted one-deterministic-counter
automata and a polynomial-time equivalence algorithm in that model.
Their Lemma~15 already uses powers of short words in a reachability
witness under counter-determinacy. Here the sparse factor graph
produces powers in a distinguishing word even when paths on the same
prefix reach different heights. Their general model uses state-dependent
final weights, a special case of our two final tests. They identify
general weighted and probabilistic one-counter equivalence as unresolved.
The same authors~\cite{MPSS25} subsequently gave a simpler, faster
polynomial-time algorithm for the deterministic weighted real-time
subclass (DWROCAs). Theorem~\ref{thm:main} allows paths reading the
same word to make independent counter choices.

Our probabilistic application concerns exact equality of acceptance
probabilities on each finite input under finite success. It makes no
convergence assertion for an infinite sum of successful silent paths.
Brázdil, Kiefer and Ku\v{c}era~\cite{BKK} study quantitative analysis of
probabilistic one-counter programs, including expected termination time
and probabilities of \(\omega\)-regular properties. Stewart, Etessami
and Yannakakis~\cite{SEY} give polynomial-time approximation algorithms
for quantitative model checking of probabilistic one-counter automata
with fixed \(\omega\)-regular specifications. Forejt, Jan\v{c}ar, Kiefer
and Worrell~\cite{FJKW} prove \PSPACE-completeness of probabilistic
one-counter bisimilarity. Kiefer, Murawski, Ouaknine, Wachter and
Worrell~\cite{KMOWW} use Laurent variables for accumulated rewards
and relate equivalence of rational-weighted visibly pushdown automata
to polynomial identity testing. A reward does not guard later moves.
Here the zero test is exactly what creates the corrections in
\eqref{eq:onestep} and \eqref{eq:adjugate}.

\subsection*{Discussion of finer complexity bounds}

For binary rational weights the witness description gives a
polynomial-time reduction to zeroness of a commutative algebraic
series. By the theorem of Balaji, Clemente, Nosan, Shirmohammadi
and Worrell~\cite[Theorem~2]{BCNSW}, this places equivalence in
\(\mathrm{coRP}^{\mathrm{PP}}\), that is, one-sided randomized
polynomial time with a \(\mathrm{PP}\) oracle. The same conclusion
holds for the unambiguous inputs of Corollary~\ref{cor:ambiguity}.
The deterministic algorithm in Section~\ref{sec:space} is independent
of this result.

The reduction needs two size bounds. We must control the bit length
of the coefficients after silent elimination and choose a polynomial
matrix dimension before we know the witness.

\medskip
\noindent\emph{Checking finite success.}
The reduction can first test the promise in polynomial time. In the
trimmed grammar of Section~\ref{sec:normalize}, before any cancellation,
we draw an arc from the head of a binary rule to either child whenever
its sibling is nullable. A cycle gives a repeatable context with empty
side yields around a useful variable. Conversely, infinitely many trees
for a fixed word would have unbounded height. Some branch would then
repeat a variable with the same input interval, giving a cycle of these
arcs. This tests finite success alone.

\medskip
\noindent\emph{The size of the coefficients.}
The proper system must have polynomial bit size, but acyclicity alone
would allow successive squaring of large integers. We use the counter
to bound the size of each empty tree. An empty-yield path of a useful
\(G_i\) variable in \eqref{eq:grammar} starts and ends at height \(j\)
and stays at or above \(j\). Since the path occurs inside a successful
tree, no configuration can repeat. Otherwise we could iterate the
intervening silent loop arbitrarily often.

We fix a time of maximum height. At each level strictly above \(j\)
up to that maximum, we record the states at the last visit at or
before that time and the first visit at or after it. If two levels have the
same ordered pair, the ascent between their left visits and the
descent between their right visits can be repeated in tandem.
Indeed the intervening path at the higher level can be translated
upward by any multiple of the level difference, with the extra ascents
before it and the extra descents after it. All these segments stay
strictly positive. This would give infinitely many successful paths
on the same input. Hence at most \(r^2\) levels occur above \(j\).
With no repeated configuration, the path has fewer than \(r(r^2+1)\)
steps. An empty tree of type \(B_i\) or \(C_i\) adds just one step
to such a path.

Thus every empty tree rooted at a useful variable has at most
\(M=r(r^2+1)\) step leaves. For a fixed variable the sequence of edge
indices determines the tree. With \(E'\) extended edges there are at
most \((E'+1)^M\) such sequences.
In particular the argument in Section~\ref{sec:pathlength} now bounds
the steps of a successful path by \(n+q(2n-1)M\) for \(n>0\), and by
\(M\) for \(n=0\), counting only step leaves.

A common denominator for the empty-tree weights is \(D_0^M\), and
each scaled product has polynomial bit length. The same bounds on the
number and size of summands apply to partial sums in the acyclic
empty-tree recursion. In the second acyclic graph a unit path uses
at most \(q\) rules, each with a polynomial-bit weight. The number
of paths has polynomial bit length and the product of the denominators
of all listed unit rules clears every path, since no rule repeats.
The subsequent terminal or binary rule contributes one more factor.
There are polynomially many listed productions. Summing in dependency
order with reduced fractions, once per variable for empty trees and
once per pair of endpoints for unit paths, therefore takes polynomial
time. This includes the separate test of the empty output coefficient.

\medskip
\noindent\emph{One matrix size for all witnesses.}
If the empty coefficient is nonzero we can return the fixed nonzero
system \(y=x\). Otherwise we substitute a generic \(D\)-square matrix
\(X_a\) for each letter, with \(D=K+1\) and distinct commuting
indeterminates in all entries of all matrices. Let \(X_w\) denote the
product in word order.

To see why this dimension suffices, suppose \(g\ne 0\). The homogeneous
part of \(\sum_w g(w)X_w\) of degree equal to the first witness length
is a polynomial matrix. We can therefore specialize it using the test
in Section~\ref{sec:detection}.
Each power uses only its cycle states. Every other gap needs just one
state. Deleting isolated states in each block preserves the selected
entry, since no mark touches them. The total number of states needed is
\[
  \sum_i |u_i|+\sum_i |v_i|+1\le D .
\]
Any unused states may be isolated. The selected coefficient is nonzero,
so the generic matrix series is nonzero. The converse is immediate.
Restricting the specialization to one homogeneous part avoids
substituting constants into an infinite series. The construction of
the generic test itself requires no witness.

\medskip
\noindent\emph{An integer system.}
To obtain integer coefficients, let \(c\) be the product of the
positive denominators of the entries of \(b_a,B,\lambda\) in
\eqref{eq:proper}. It has polynomial bit length. Rescaling by
\(Z=Y((c^2X_a)_{a\in A})/c\) gives
\[
 Z=\sum_a (c b_a)X_a+c B(Z,Z),\qquad
 (c\lambda)Z=\sum_w c^{2|w|}g(w)X_w .
\]
The scaling preserves zeroness. Flattening the matrices gives
\(qD^2\) scalar equations with polynomially many monomials and binary
integer coefficients of polynomial size. As first component we add
\(\sum_{i,j} t_{ij}((c\lambda)Z)_{ij}\) with fresh indeterminates
\(t_{ij}\). It vanishes exactly when every output entry does.
All terms of degree zero or one in the unknowns have coefficients
vanishing at the origin of the indeterminates, as required for
properness in~\cite{BCNSW}.

Balasubramanian and Majumdar~\cite[Appendix~D]{BM} also use generic
matrices to test identities of algebraic word series at a supplied
dimension. The extra ingredient here is a polynomial dimension that
suffices for every inequivalent pair, together with the size bound
for silent elimination. The independent-gap argument gives the
explicit length estimates over arbitrary fields.

\medskip
\noindent\emph{A separate bound for unambiguous inputs.}
For the language problems in Corollary~\ref{cor:ambiguity} under the
unambiguity promise, the compressed witness also gives a
\(\Pi_2^{\mathrm P}\) upper bound. We write a candidate as
\(x_1^{n_1}\cdots x_m^{n_m}\), using exponent one for each nonempty
literal and omitting empty literals. The list of words and binary
exponents has polynomial size. For either machine, membership of this
candidate is in \(\mathrm{NP}\).

To see why, we encode the blocks by distinct letters \(a_1,\ldots,a_m\)
and restrict the input to \(a_1^*\cdots a_m^*\). On reading \(a_i\)
the new machine simulates the first reading step on \(x_i\), then the rest
of that block silently. Finite control stores the position in the
block, allowing the original silent steps throughout and acceptance
only at a block boundary. The order restriction and this
simulation need only polynomially many states. The grammar of
Section~\ref{sec:drain} thus gives a polynomial-size context-free
grammar for the restricted inverse image. Its Parikh image contains
\((n_1,\ldots,n_m)\) exactly when the original machine accepts the
candidate, since the order fixes the entire coded word. Membership
of a binary vector in this image is in \(\mathrm{NP}\) by Verma,
Seidl and Schwentick~\cite[Theorem~4 and Lemma~5]{VSS}. The empty
candidate needs only the usual nullability test. Guessing a description
and comparing the two membership answers therefore puts inequivalence
in \(\mathrm{NP}^{\mathrm{NP}}\). Unambiguity enters through the
guarantee that some such description suffices.

\subsection{Bounded languages and the obstruction for stacks}

Honkala~\cite{Honkala} studied equivalence for algebraic series with
bounded support. Our restriction concerns only the first word of
disagreement. Even over a binary alphabet, a one-counter series can
have support \(A^*\) while its counter stays at zero.

Balaji, Clemente, Nosan, Shirmohammadi and Worrell~\cite[Corollary~5]{BCNSW}
give an algorithm for multiplicity equivalence of context-free grammars
restricted to a given bounded language \(w_1^*\cdots w_j^*\). In our
setting the needed product depends on an unknown witness. For counting
series, one could first use Lemmas~\ref{lem:context} and~\ref{lem:quotient}
to enumerate every list of literals and periods allowed by
\eqref{eq:description}. Starring the nonempty literals as well gives a
finite family of bounded languages covering every possible first witness.
A discrepancy on any member is a genuine discrepancy. The generic
matrix construction avoids this enumeration.

Our companion paper on reversal-bounded counters~\cite[Appendices~A
and~B]{PW} also gives the common suffix criterion, the one-counter
quotient and the order bound of Lemmas~\ref{lem:context}--\ref{lem:order}.
Its multicounter result takes a reversal bound as input. Here the
single counter can reverse direction arbitrarily often.

The algebraic argument of Sections~\ref{sec:order}
and~\ref{sec:intervals} gives a cutoff for each fixed \(d,k\). How
large a test do we need to detect a nonzero series? For one counter,
\eqref{eq:dimension} supplies a bound via Lemma~\ref{lem:context}.
With a general stack, even an unambiguous grammar can have exponentially
many independent blocks modulo every finite-dimensional space of
suffix functions. A simple example is the grammar
\[
 S\longrightarrow 0S0\ \mid\ 1S1\ \mid\ \# .
\]
It generates precisely the words \(x\#x^{\mathrm{rev}}\) for binary
\(x\), and each outer letter pair forces the next production. Let
\(f\) be its indicator. For any \(L\ge 1\), let \(c_v\) be a nonzero
family of coefficients indexed by binary words of length \(L\).
For a binary prefix \(x\),
the row at \(x\) of \(\sum_v c_v M_v\), restricted to suffixes starting
with \(\#\), has value \(c_v\) at
\(\#v^{\mathrm{rev}}x^{\mathrm{rev}}\) and zero elsewhere. Since
\(|v|=L\) fixes the split after the marker, different \(x\) give
disjoint nonempty supports. No finite-dimensional \(U\) contains these
infinitely many independent rows. The \(2^L\) families \([M_v]_U\)
are thus independent, so \(d_L(f;U)\ge 2^L\) and \eqref{eq:threshold}
fails at every scale. For another limitation of series methods for
unambiguous grammars see Makarov~\cite{Makarov}. The example rules out
the dimension criterion for this series, even though its first nonzero
word is just \(\#\). It gives no obstruction to other tests for general
unambiguous grammars.

\section*{Formalization}

A companion Lean~4 archive (\texttt{weighted-\allowbreak one-\allowbreak counter-\allowbreak automata-\allowbreak equivalence-\allowbreak pspace-\allowbreak lean4-\allowbreak v101.tar.gz}) formalizes Theorems~\ref{thm:main} and~\ref{thm:gaps}, Corollary~\ref{cor:ambiguity}, and Lemmas~\ref{lem:context}, \ref{lem:quotient}, and~\ref{lem:order}. Because the archive uses a flat layout containing its own \texttt{README.md} and \texttt{SCOPE.md}, extract it into a fresh subdirectory and run the read-only verification command there (passing the \texttt{logs} and \texttt{Woca.ndjson.xz} arguments to \texttt{audit.py}):
\begin{quote}\scriptsize\ttfamily
mkdir -p lean4\\
tar -xzf weighted-one-counter-automata-equivalence-pspace-lean4-v101.tar.gz -C lean4\\
(cd lean4 \&\& sha256sum -c SHA256SUMS \&\& python3 -W error -IB audit.py logs Woca.ndjson.xz)
\end{quote}

\section*{Author contributions and disclosure}

Qian Peng and Peiwei Wu conceived the research program, formulated the algorithmic framework and proof strategy, reviewed and revised the manuscript and the Lean 4 formalization scope, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, Lean 4 formalization, verification scripting, and manuscript drafting.


\begin{thebibliography}{99}

\bibitem{BCNSW}
Nikhil Balaji, Lorenzo Clemente, Klara Nosan, Mahsa Shirmohammadi, and
James Worrell.
Multiplicity problems on algebraic series and context-free grammars.
In \emph{LICS 2023}, pp.~1--12, 2023. \href{https://arxiv.org/abs/2304.14145}{arXiv:2304.14145}.

\bibitem{BM}
A.~R. Balasubramanian and Rupak Majumdar.
\href{https://hexagonmath.org/2612.11758v1}{Equivalence of deterministic
hierarchical state machines and algebraic branching programs}.
Hexagon 2612.11758v1, 2026.

\bibitem{BG}
Stanislav Böhm and Stefan Göller.
\href{https://doi.org/10.1007/978-3-642-22993-0_20}{Language equivalence
of deterministic real-time one-counter automata is NL-complete}.
In \emph{MFCS 2011}, LNCS 6907, pp.~194--205, 2011.

\bibitem{BGJ}
Stanislav Böhm, Stefan Göller, and Petr Jan\v{c}ar.
Equivalence of deterministic one-counter automata is NL-complete.
In \emph{STOC 2013}, pp.~131--140, 2013. \href{https://arxiv.org/abs/1301.2181}{arXiv:1301.2181}.

\bibitem{BKK}
Tomá\v{s} Brázdil, Stefan Kiefer, and Antonín Ku\v{c}era.
Efficient analysis of probabilistic programs with an unbounded counter.
In \emph{CAV 2011}, pp.~208--224, 2011. \href{https://arxiv.org/abs/1102.2529}{arXiv:1102.2529}.

\bibitem{Dudenhefner}
Andrej Dudenhefner.
\href{https://drops.dagstuhl.de/entities/document/10.4230/LIPIcs.FSCD.2022.16}{Certified
decision procedures for two-counter machines}.
In \emph{FSCD 2022}, LIPIcs 228, pp.~16:1--16:18, 2022.

\bibitem{Parikh}
Javier Esparza, Pierre Ganty, Stefan Kiefer, and Michael Luttenberger.
Parikh's theorem: A simple and direct automaton construction.
\emph{Information Processing Letters}, 111, pp.~614--619, 2011.
\href{https://arxiv.org/abs/1006.3825}{arXiv:1006.3825}.

\bibitem{FJKW}
Vojt\v{e}ch Forejt, Petr Jan\v{c}ar, Stefan Kiefer, and James Worrell.
Bisimilarity of probabilistic pushdown automata.
In \emph{FSTTCS 2012}, LIPIcs 18, pp.~448--460, 2012. \href{https://arxiv.org/abs/1210.2273}{arXiv:1210.2273}.

\bibitem{Honkala}
Juha Honkala.
\href{https://doi.org/10.1007/3-540-63246-8_17}{Decision problems
concerning algebraic series with noncommuting variables}.
In \emph{Structures in Logic and Computer Science}, LNCS 1261,
pp.~281--290, 1997.

\bibitem{KMOWW}
Stefan Kiefer, Andrzej S.~Murawski, Joël Ouaknine, Björn Wachter, and
James Worrell.
On the complexity of equivalence and minimisation for \(\mathbb Q\)-weighted
automata. \emph{Logical Methods in Computer Science}, 9(1), article~8,
2013. \href{https://arxiv.org/abs/1302.2818}{arXiv:1302.2818}.

\bibitem{MakBound}
Vladislav Makarov.
\href{https://doi.org/10.1007/978-3-030-81508-0_23}{Bounded languages
described by GF(2)-grammars}.
In \emph{DLT 2021}, LNCS 12811, pp.~279--290, 2021.
\href{https://arxiv.org/abs/1912.13401}{arXiv:1912.13401}.

\bibitem{Makarov}
Vladislav Makarov.
Why the equivalence problem for unambiguous grammars has not been solved
back in 1966? \href{https://arxiv.org/abs/2212.03786}{arXiv:2212.03786}, 2022.

\bibitem{MM}
Vladislav Makarov and Marat Movsin.
Finer characterization of letter-bounded languages described by
GF(2)-grammars. \emph{Algebra i Analiz}, 38(1), pp.~198--234, 2026.
See also \href{https://arxiv.org/abs/2312.06609}{arXiv:2312.06609}.

\bibitem{MPSS23}
Prince Mathew, Vincent Penelle, Prakash Saivasan, and A.~V. Sreejith.
Weighted one-deterministic-counter automata.
In \emph{FSTTCS 2023}, LIPIcs 284, pp.~39:1--39:23, 2023.
\href{https://arxiv.org/abs/2301.13456}{arXiv:2301.13456}.

\bibitem{MPSS25}
Prince Mathew, Vincent Penelle, Prakash Saivasan, and A.~V. Sreejith.
Equivalence of deterministic weighted real-time one-counter automata.
In \emph{Logic and Its Applications, ICLA 2025}, pp.~176--189, 2025.
\href{https://arxiv.org/abs/2411.03066}{arXiv:2411.03066}.

\bibitem{PW}
Qian Peng and Peiwei Wu.
\href{https://doi.org/10.5281/zenodo.25851024}{Equivalence of field-weighted
reversal-bounded multi-counter automata}.
Zenodo, 2026.

\bibitem{SEY}
Alistair Stewart, Kousha Etessami, and Mihalis Yannakakis.
Upper bounds for Newton's method on monotone polynomial systems, and
P-time model checking of probabilistic one-counter automata.
In \emph{CAV 2013}, pp.~495--510, 2013. \href{https://arxiv.org/abs/1302.3741}{arXiv:1302.3741}.

\bibitem{VP}
Leslie G.~Valiant and Michael S.~Paterson.
\href{https://doi.org/10.1016/S0022-0000(75)80005-5}{Deterministic one-counter automata}.
\emph{Journal of Computer and System Sciences}, 10(3), pp.~340--350, 1975.

\bibitem{VSS}
Kumar Neeraj Verma, Helmut Seidl, and Thomas Schwentick.
\href{https://doi.org/10.1007/11532231_25}{On the complexity of
equational Horn clauses}.
In \emph{CADE 2005}, LNCS 3632, pp.~337--352, 2005.

\end{thebibliography}
\end{document}